\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{001}
\newcommand{\PLversion}{1.0.4}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\newif\ifPGtikz
\IfFileExists{tikz.sty}{\usepackage{tikz}\PGtikztrue}{\usepackage{xcolor}}
\ifdefined\stockheight\stockheight=\paperheight\stockwidth=\paperwidth\fi
\definecolor{oldpoint}{RGB}{24,91,97}
\definecolor{splitpoint}{RGB}{170,57,38}
\definecolor{joinline}{RGB}{93,115,121}
\hypersetup{
  pdftitle={The First Mills Number on Fourteen Vertices: The q = 3 Case of F\"uredi's Conjecture},
  pdfauthor={Troy Valiyaparampil},
  pdfsubject={The first Mills number 7/23 on fourteen vertices, the fractional matching maximum 23/7 and sharp bounds for pair coverings.},
  pdfkeywords={intersecting hypergraphs, fractional matchings, covering designs, Mills numbers, all-to-all comparison, MSC 05B40, 05C65}}
\newcommand{\fileurl}{https://github.com/troytsv/project-lemma/blob/mills-14-v1.0.4/problems/001-mills-number-14}
\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}
\title{The First Mills Number on Fourteen Vertices:\\The \(q=3\) Case of F\"uredi's Conjecture}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\begin{document}
\maketitle
\begin{abstract}
How small can the largest vertex load be in an intersecting hypergraph
on fourteen vertices whose nonnegative edge weights sum to one? We prove
that the minimum is \(7/23\). Equivalently, the largest fractional
matching number of such a hypergraph is \(23/7\). This establishes the
case \(q=3\) of a conjecture of F\"uredi on intersecting hypergraphs
with \(q^2+q+2\) vertices. A covering recorded by Colin Barker in 2008
attains the bound. For the converse, we reduce a hypothetical counterexample
to fourteen or fewer positive edge weights. Counting repeated
intersections and unused vertex capacity forces exactly twelve edges of
size four and two of size five. The incidences outside the two larger
edges then give a contradiction. The argument applies to arbitrary real
weights and is formally verified in Lean~4. For pair coverings it implies
that at least fifteen blocks are required whenever the block size is
strictly less than \(7/23\) of the number of points. In particular, the
covering number of seventy points by blocks of size twenty-one is fifteen.
\end{abstract}
\begingroup
\rightskip=10em plus 1fil
\PLsubjects{intersecting hypergraphs, fractional matchings, covering designs, Mills numbers, all-to-all comparison}{05B40, 05C65}
\endgroup

\section{Introduction}
In a pair covering every two points lie together in some block. With a
fixed number of blocks, how small can the largest block be as a fraction
of all the points? Mills studied the extremal ratios through thirteen
blocks \cite{mills}. The same question arises in distributed computation:
if each pair of data items must share a machine, the largest fraction
of the data stored on one machine determines the storage requirement
\cite{hhs}.

Let \(V\) be a set of \(m\) vertices. An \emph{intersecting family} on
\(V\) is a family of nonempty subsets, every two of which intersect.
Give its members nonnegative real weights \(w_A\), and define the
load \(\ell_x=\sum_{A\ni x}w_A\) at each vertex. When \(\sum_A w_A=1\),
the minimum possible value of \(\max_x\ell_x\), taken over families
and weightings, is the first Mills number \(M_1(m)\) \cite{gk}.
The minimum exists: there are finitely many supports and the normalized
weightings on each nonempty support form a compact simplex if zero
weights are allowed.

To pass from blocks to this formulation, replace each point by the set
of indices of blocks containing it. These \emph{patterns} intersect
because blocks cover pairs. Points with the same pattern contribute their
combined mass. Conversely, make each pattern a point and each vertex
the index of a block consisting of the patterns that contain it.
The largest load is preserved in both directions. This identifies
\(M_1(m)\) with the all-to-all comparison data limit \(L(m)\)
\cite[Lemma~3.1]{hhs}. Unused indices can be added as isolated vertices.
For unweighted finite data items one takes rational weights and clears
denominators. This gives the same optimum: on a fixed support the
normalized load minimization is a linear program with rational data,
so it has a rational optimizer \cite[Lemmas~3.1 and 3.4]{hhs}.

A fractional matching is a nonnegative weighting with all loads at
most one. Let \(\mu(m)\) denote the largest attainable mass of a
fractional matching on an intersecting hypergraph with at most \(m\)
vertices. A probability distribution with maximum load \(c>0\) scales
to a fractional matching of mass \(1/c\). In the other direction,
normalizing any matching of positive mass \(W\) gives maximum load at
most \(1/W\). Hence \(\mu(m)=1/L(m)\).

\begin{theorem}\label{thm:main}
\(M_1(14)=L(14)=7/23\), or equivalently \(\mu(14)=23/7\).
\end{theorem}

\section*{Related work}
F\"uredi conjectured that \(\mu(q^2+q+2)\le q+2/(2q+1)\), with equality
when a projective plane of order \(q\) exists
\cite[Conjecture (6.3)]{furedi90}, and restated this in
\cite[Conjecture 4.9]{furedi94}.
For \(q=3\) the predicted \(23/7\) exceeds the bound \(13/4\) for
intersecting 4-uniform hypergraphs \cite{furedi}. An edge of size at most three meets every edge,
so its loads would bound the mass by 3. If all edges had size at least
five, the fourteen loads would bound it by \(14/5\). An optimum must mix
sizes. Barker's archived covering
\cite{barker} already gives the attainable direction of Theorem~\ref{thm:main}.
We prove the reverse inequality for every such family.\footnote{Priority for the fourteen-block inequality remains open.
We consulted \cite[refs.~31, 34, 35]{gkp} for Todorov's 1985 Sofia
dissertation \emph{Combinatorial Coverings} and his 1986 paper
\emph{A table for the coverings of pairs} (pp.~472--481).
The \href{https://plus.cobiss.net/cobiss/bg/en/bib/1240695268}{COBISS record}
identifies the volume. The \href{https://www.math.bas.bg/smb/PK/15-1986.pdf}{proceedings contents}
list the paper on p.~472 and the next on p.~482.
Reference~34 in \cite{gkp} notes that
the table's lower-bound methods also appear in \cite{todorov89}.
The publisher's abstract of \cite{todorov89} reports improved bounds
for fixed \(n/k\) and sufficiently large \(k\), but does not specify
the fourteen-block case. We could not consult any of the three full
texts and cannot rule out an earlier proof.}

\section{A covering attaining the bound}
The following construction recovers Barker's covering up to relabeling.
In the projective plane of order three, the four lines through a
point \(p\) partition the other twelve points into triples \(T_0,T_1,T_2,T_3\).
Split \(p\) into \(x,y\) as in Figure~\ref{fig:split}.
On the chosen line, adjoin \(x\) and \(y\) separately to \(T_0\), giving
two four-sets of weight 3. Adjoin both new points to each of the other
triples, giving three five-sets of weight 6. The nine lines avoiding \(p\)
each have weight 5.

\begin{figure}[ht]
\small\begingroup\centering
\ifPGtikz
  \newcommand{\markat}[3]{\node[inner sep=0pt] at (#1,#2) {#3};}
  \newcommand{\disc}[4]{\fill[#4] (#1,#2) circle[radius={#3*0.5pt}];}
  \newcommand{\ray}[5]{\draw[joinline,line width=.8pt] (#1,#2)--++(#5,{#5*#4/#3});}
  \begin{tikzpicture}[x=1pt,y=1pt]
\else
  \newcommand{\markat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
  \newcommand{\disc}[4]{\put(#1,#2){\color{#4}\circle*{#3}}}
  \newcommand{\ray}[5]{\put(#1,#2){\color{joinline}\line(#3,#4){#5}}}
  \setlength{\unitlength}{1pt}\linethickness{.8pt}
  \begin{picture}(460,120)
\fi
\newcommand{\oldpt}[2]{\disc{#1}{#2}{6}{oldpoint}}
\newcommand{\splitpt}[3]{\disc{#1}{#2}{14}{splitpoint}\markat{#1}{#2}{\color{white}\(#3\)}}
\markat{69}{111}{\textbf{(a)} Four lines through \(p\)}
\markat{222}{111}{\textbf{(b)} Two sets of weight 3}
\markat{383}{111}{\textbf{(c)} Three sets of weight 6}
\ray{17}{51}{2}{1}{84}  \oldpt{53}{69}\oldpt{77}{81}\oldpt{101}{93}\markat{119}{93}{\(T_0\)}
\ray{17}{51}{6}{1}{84}  \oldpt{53}{57}\oldpt{77}{61}\oldpt{101}{65}\markat{119}{65}{\(T_1\)}
\ray{17}{51}{6}{-1}{84} \oldpt{53}{45}\oldpt{77}{41}\oldpt{101}{37}\markat{119}{37}{\(T_2\)}
\ray{17}{51}{2}{-1}{84} \oldpt{53}{33}\oldpt{77}{21}\oldpt{101}{9}\markat{119}{9}{\(T_3\)}
\splitpt{17}{51}{p}
\newcommand{\chosenrow}[2]{%
  \markat{174}{#1}{\(T_0\)}\ray{196}{#1}{1}{0}{72}%
  \oldpt{196}{#1}\oldpt{220}{#1}\oldpt{244}{#1}\splitpt{268}{#1}{#2}}
\chosenrow{69}{x}\chosenrow{33}{y}
\newcommand{\otherrow}[2]{%
  \markat{324}{#1}{\(T_{#2}\)}\ray{346}{#1}{1}{0}{96}%
  \oldpt{346}{#1}\oldpt{370}{#1}\oldpt{394}{#1}%
  \splitpt{418}{#1}{x}\splitpt{442}{#1}{y}}
\otherrow{83}{1}\otherrow{51}{2}\otherrow{19}{3}
\ifPGtikz\end{tikzpicture}\else\end{picture}\fi
\par\endgroup\smallskip
\refstepcounter{figure}\label{fig:split}
\noindent\textbf{Figure~\thefigure.} Splitting \(p\) in \(\mathrm{PG}(2,3)\).
The two rows in (b) use the same three old points. Each row in (c) uses
a different triple and both new points. The nine lines avoiding \(p\) are unchanged.
\end{figure}

The retained lines meet one another, and each meets every triple once. The two four-sets on \(T_0\)
share three points, and each five-set contains both \(x\) and \(y\).
The family therefore intersects. Each old point lies on three retained lines
and receives another 6 from its triple, either as \(3+3\) or as \(6\).
Its load is \(3\cdot5+6=21\), and each new point
receives \(3+3\cdot6=21\) (Table~\ref{tab:loads}).

\begin{table}[ht]
\small
\refstepcounter{table}\label{tab:loads}
\noindent\textbf{Table~\thetable.} Mass and loads before normalization. Each load refers to one vertex of the given kind.\par
\smallskip
\noindent\renewcommand{\arraystretch}{1.1}%
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\hline
Pattern & Count & Weight & Mass & \(v\in T_0\) & \(v\in T_i,\ i>0\) & \(x\) or \(y\)\\
\hline
Unchanged line & 9 & 5 & 45 & 15 & 15 & 0\\
\(T_0\) with \(x\) or \(y\) & 2 & 3 & 6 & 6 & 0 & 3\\
\(T_i\) with \(x,y\), \(i>0\) & 3 & 6 & 18 & 0 & 6 & 18\\
\hline
Total & 14 & & 69 & 21 & 21 & 21\\
\hline
\end{tabular*}
\end{table}

\noindent The total mass is \(9\cdot5+2\cdot3+3\cdot6=69\). After normalization all
loads equal \(21/69=7/23\). Replacing each
pattern by as many distinguishable copies as its integer weight gives
fourteen blocks of size 21 on 69 points. For the relabeling to Barker's blocks,
see \href{\fileurl/l14/classify/verify_barker.py}{\texttt{l14/classify/verify\_barker.py}}.

\section{A deficit on four-element patterns}
Keep the scale of Table~\ref{tab:loads}. To prove the other direction,
suppose all loads are at most 21 and the total weight \(W\) exceeds 69. Any normalized distribution with maximum
load below \(7/23\) can be scaled to these bounds. Discard zero-weight patterns and, on the remaining support, maximize
total mass subject to the fourteen capacities and nonnegativity. Call the new total \(W\) as well, so \(W>69\). Each
variable is bounded by 21, so a maximizing extreme point exists. Its
positive incidence columns are linearly independent, since any dependence
allows small perturbations in both directions preserving all loads and
nonnegativity. We may therefore assume at most fourteen positive
patterns. This is the support reduction of \cite[Lemma 3.2]{hhs}.

In the following sums, patterns range over the positive support. Summing the loads on a pattern \(A\) of size \(r\) gives
\begin{equation}\label{eq:edge}
21r\ \ge\sum_{x\in A}\ell_x
= W+(r-1)w_A+\sum_{B\ne A} (|A\cap B|-1)w_B .
\end{equation}
All summands on the right are nonnegative. Thus every pattern has size
at least four, each size-four pattern weighs less than 5, and each
size-five pattern weighs less than 9. Write \(\F\) for the four-element
patterns, \(t=|\F|\), and \(\G\) for the remaining patterns. Set
\[
 H=\sum_{B\in\G}w_B,\qquad E=\sum_B(|B|-4)w_B,\qquad
 S=\sum_{x\in V}(21-\ell_x)=294-4W-E .
\]
Then \(H\le E<18\). Since \(W-H>51\), we have \(11\le t\le14\).
Every vertex lies in a member of \(\F\), since
\(\ell_x\ge21-S=4W+E-273>3+E>H\).
Define the positive deficits \(\delta_A=5-w_A\) for \(A\in\F\) and
\[
 D=\sum_{A\in\F}\delta_A=5t-W+H .
\]
Thus \(D\) measures how far the four-sets fall short of weight 5 each.
In the equality example of Table~\ref{tab:loads} the nine retained lines
contribute nothing to \(D\), but the two sets on \(T_0\) contribute
\(2(5-3)=4\). Under the strict hypothesis \(W>69\), each deficit
limits the weight of repeated intersections. Indeed,
\eqref{eq:edge} applied to \(A\in\F\) gives
\begin{equation}\label{eq:repeats}
 \sum_{B\ne A} (|A\cap B|-1)w_B < 3\delta_A .
\end{equation}

\begin{lemma}\label{lem:small}
The total deficit satisfies \(D\ge4\).
\end{lemma}
\begin{proof}
Let \(d_x\) be the number of members of \(\F\) containing \(x\).
If \(D<4\), then \(d_x\le4\) for every \(x\), because five incident
members would weigh at least \(25-D>21\). For each \(A\in\F\),
\(\sum_{x\in A} d_x\ge t+3\) by counting the intersection with every
member, including \(A\) itself. Since every vertex lies in some \(A\)
and the other three degrees sum to at most 12, \(d_x\ge t-9\).
Also \(\sum_xd_x=4t\). Double counting now gives
\[
(t-9)(56-4t)\ \le\ \sum_x d_x(4-d_x)
=\sum_{A\in\F}\sum_{x\in A}(4-d_x)\ \le\ t(13-t).
\]
For \(t=11,12,13,14\) the left and right sides are respectively
\((24,22),(24,12),(16,0),(0,-14)\). In each pair the left side exceeds the right.
\end{proof}

\newpage
\begin{lemma}\label{lem:outside}
Any vertex outside all members of \(\G\) lies in at least five members
of \(\F\). If \(\G\ne\varnothing\) and \(O\) is a set of such vertices,
then \(4|O|\le 3D\).
\end{lemma}
\begin{proof}
Let \(x\) be such a vertex and \(k=d_x\ge1\). For each incident four-set
\(A\), summing the loads on \(A\setminus\{x\}\) gives
\(63\ge W-\ell_x+3w_A\), since every pattern missing \(x\) meets
\(A\) elsewhere. Summing over the \(k\) choices of \(A\) gives
\(63k\ge kW+(3-k)\ell_x\). For \(k\le3\) this implies \(W\le63\).
For \(k=4\) it implies \(4W\le252+21\). Thus \(k\ge5\) and the
deficit of the incident four-sets is \(5k-\ell_x\ge4\).
When \(\G\ne\varnothing\), each four-set meets a member of \(\G\), so it has at most three vertices
in \(O\). Summing the deficits on \(O\) proves the claim.
\end{proof}

\section{Reduction to two five-element patterns}
By Lemma~\ref{lem:small}, \(5t=W-H+D>69-18+4=55\).
Thus \(t\ge12\) and \(|\G|\le2\). If \(\G\) were empty then
\(D=5t-W<1\). If \(\G=\{Q\}\), then \(t\le13\), so
\(w_Q=D+W-5t>8\). Since \(E=(|Q|-4)w_Q<18\), \(|Q|\le6\).
For \(|Q|=5\), equation~\eqref{eq:edge} gives \(w_Q<9\). For
\(|Q|=6\), the same bound follows from \(E<18\). Consequently \(D<5\).
At least eight vertices lie outside \(Q\), contradicting
Lemma~\ref{lem:outside}.

We have \(t=12\) and two members of \(\G\), of total weight
\(H=W-60+D>13\). At least one, \(Q\), has size five, since otherwise
\(E\ge2H\). Suppose the other, \(R\), has size at least six and weight
\(g\). Then \(g=H-w_Q>4\). If \(|R|\ge7\), then \(E\ge H+2g>21\).
If \(|R|=6\), then \(E=H+g=2H-w_Q<18\), hence \(H<27/2\) and
\(D<9/2\). As \(Q\) meets \(R\), at least four vertices are outside
both, which would give \(16\le 3D<27/2\).
It remains to consider two five-element patterns \(Q_1,Q_2\).

\section{Two five-element patterns}
Let \(I=Q_1\cap Q_2\), \(j=|I|\ge1\), and \(O=V\setminus(Q_1\cup Q_2)\),
so \(|O|=4+j\). Now \(E=H\) and \(D=60-W+H<9\).
Lemma~\ref{lem:outside} gives \(4(4+j)\le3D<27\), whence \(j\le2\).
Write \(m\) for the number of four-sets meeting \(I\) and \(D_I\)
for their total deficit. A four-set missing \(I\) meets the two
five-sets in different vertices and has at most two vertices in \(O\).
A four-set meeting \(I\) has at most three. Consequently
\begin{equation}\label{eq:outside}
 5|O|\le 24+m,\qquad 4|O|\le2D+D_I .
\end{equation}

\emph{Two common vertices.}
Here \(|O|=6\), \(D\ge8\) and \(H=W-60+D>17\). By
\eqref{eq:outside}, \(m\ge6\). The four-sets meeting \(I\) weigh at
least \(30-D>21\). But the two vertices in \(I\) can carry at most
\(2(21-H)<8\) from these four-sets.

\emph{One common vertex.}
Write \(I=\{v\}\) and \(s_v=21-\ell_v\). Then \(0\le s_v\le S\) and
\(D_I=5m-21+H+s_v\). If \(m\ge3\), the load at \(v\) is at least
\(H+15-D=W-45>24\). If \(m\le1\), the second bound in
\eqref{eq:outside} gives
\[
20\le2D+D_I\le104-2W+3H+s_v
 <20-3S+s_v\le20,
\]
where \(H=294-4W-S<18-S\). Hence \(m=2\), and the ten four-sets
missing \(v\) have total deficit \(D-D_I=71-W-s_v<2\).

Any two distinct members of those ten four-sets \(A,B\) meet in exactly one vertex. A
second common vertex would give \(3\delta_A+\delta_B>5\) and
\(3\delta_B+\delta_A>5\) by \eqref{eq:repeats}, so their total deficit
would exceed \(5/2\). Furthermore \(20\le3D\) gives \(H>47/3\).
Each five-set therefore weighs more than \(47/3-9=20/3\). A four-set
missing \(v\) has \(\delta_A<2\), so \eqref{eq:repeats} forces it to
meet each five-set exactly once. Its remaining two vertices are in \(O\).

Group the ten four-sets by their unique vertex in \(Q_1\setminus\{v\}\).
Within a group their outside pairs must be disjoint, since the four-sets
already share the vertex indexing their group. Five outside vertices
accommodate at most two disjoint pairs. The four groups can therefore
hold at most eight four-sets. This contradiction establishes
Theorem~\ref{thm:main}.

\section{Consequences for coverings}
For \(2\le k\le v\), let \(C(v,k,2)\) denote the minimum number of
\(k\)-subsets of a \(v\)-set covering all unordered pairs of distinct
points. The dual connection between coverings and fractional matchings
appears in \cite[Proposition (3.2) and inequality (3.3)]{furedi90}.
\begin{corollary}\label{cor:threshold}
If \(7v>23k\), then \(C(v,k,2)\ge15\).
\end{corollary}
\begin{proof}
Give each point mass \(1/v\). If fourteen or fewer blocks cover all
pairs, their point patterns give an intersecting distribution on at
most fourteen indices. Every used index has load \(k/v\). Hence
\(k/v\ge L(14)=7/23\), contrary to the hypothesis.
\end{proof}

\begin{corollary}\label{cor:families}
For each positive integer \(n\),
\[
 C(70n,21n,2)=15,\qquad C(69n,21n,2)=14 .
\]
\end{corollary}
\begin{proof}
In any pair covering, replace each point by \(n\) copies and each
block by the union of the corresponding groups of copies. Pairs from
different groups remain covered, and a block containing an original
point covers all pairs within its group. A published fifteen-block
covering on 70 points \cite{irsi,meliwat,canli} therefore gives the
first upper bound. Corollary~\ref{cor:threshold} gives its lower bound
since \(490n>483n\).

Barker's construction gives the second upper bound. Each point must
belong to at least four blocks: three blocks through it could cover
at most \(3(21n-1)<69n-1\) other points. Thus there are at least
\(4\cdot69n\) incidences, more than thirteen blocks of size \(21n\)
can supply. This also shows why the inequality in
Corollary~\ref{cor:threshold} is strict.
\end{proof}

\paragraph{Comparison with covering records.}
For example, \(7\cdot33>23\cdot10\) and \(7\cdot43>23\cdot13\).
The fifteen-block constructions of Michael Dambmann in the La Jolla
archive \cite{gordon} consequently give \(C(33,10,2)=C(43,13,2)=15\).
The supplementary table \href{\fileurl/results/ten-exact.csv}{\texttt{results/ten-exact.csv}} lists
ten pairs for which the archived upper bound is fifteen and neither
the bound of Hall, Horsley and Stinson \cite[Theorem~1.5]{hhs} nor our
preliminary inequality \(L(14)>3/10\) gives fifteen. The full comparison
in \href{\fileurl/results/pair-coverings.csv}{\texttt{results/pair-coverings.csv}} uses version 1.2.1 of the archive.
These are applications of a single inequality. The dated comparison
does not establish priority for individual covering numbers.

\section*{Concluding remarks}
Splitting \(p\) balances the load exactly at the boundary where
Corollary~\ref{cor:threshold} ceases to exclude fourteen blocks.
Paper~017 \cite[Theorem~1]{unique} shows that every optimizer
has this form. Once zero-weight edges are removed, one permutation
of the vertices identifies both the support of Section~2 and the weights
of Table~\ref{tab:loads} at the same scale.

For \(q=4\), F\"uredi's conjecture predicts \(\mu(22)=4+2/9=38/9\),
or \(M_1(22)=9/38\). The deficit argument here uses the fourteen-vertex
bound on the support and does not establish the corresponding upper
bound on \(\mu(22)\).

\clearpage
\section*{Verification}

The Lean~4.24.0 proof of Theorem~\ref{thm:main} covers real weights,
support reduction and both sharp inequalities. In namespace \texttt{L14},
\texttt{mills\_eq\_seven\_twentyThree} gives the infimum of the maximum
normalized load and \texttt{fractional\_matching\_maximum} the greatest
mass at unit capacity. The declaration \texttt{L14.covering\_card\_lower\_bound}
proves Corollary~\ref{cor:threshold} for indexed blocks of size at most
\(k\). Lean also checks both families in Corollary~\ref{cor:families}
and their attaining coverings. The principal theorems use only propositional
extensionality, classical choice and quotient soundness.

The source archive includes the Lean~4.36.0 port, the pinned library
manifest, replay instructions and covering certificates. Separate
Python verifiers check all 2,346 pairs on 69 points and all 2,415 on
70 points. A permutation of the fourteen block indices identifies
Barker's covering with the patterns of Section~2. The search used
floating-point linear programs to find supports only. The proof of
optimality is independent of that search.

\medskip\noindent The supplementary tables and verification files are available at
\par\smallskip\noindent{\small\ttfamily
\def\releaseurl{https://github.com/troytsv/project-lemma/releases/tag/mills-14-v1.0.4}%
\href{\releaseurl}{\releaseurl}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the project and requested formal verification. AI systems in OpenAI Codex helped select the problem, developed the arguments, ran the searches, wrote the Lean proofs and drafted the paper.

\raggedright
\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}